\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[title]{appendix}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\pdftrailerid{}
\hypersetup{pdfauthor={Peter Graham},
  pdftitle={Proof of Williams's full-twist conjecture for the linear Coxeter element in type A}}
\newtheorem{theorem}{Theorem}
\theoremstyle{definition}
\newtheorem{observation}{Observation}
\title{Proof of Williams's full-twist conjecture for the linear Coxeter element in type A}
\author{Peter Graham\\ \small\url{https://orcid.org/0009-0007-8493-1505}}
\date{December 29, 2026}

\begin{document}
\clubpenalty=10000
\widowpenalty=10000
\setlength{\abovedisplayskip}{6pt}\setlength{\belowdisplayskip}{6pt}
\maketitle

\begin{abstract}
We prove Nathan Williams's full-twist conjecture in type A for the linear Coxeter element $c = (1\,2\cdots n)$ and all $n \ge 1$. Place the vertices of the complete graph $K_n$ counterclockwise from $1$ to $n$ on a circle; to each edge $ij$ attach a full twist of strands $i$ and $j$ in the $n$-strand braid group $B_n$, namely the square of Bessis's dual lift of the transposition $(ij)$. Multiplying these twists once per edge gives the full twist of all $n$ strands if and only if every triangle's edges occur in counterclockwise order up to rotation. Necessity was known; we prove sufficiency for all $n$ and give a direct proof of necessity. Inducting on $n$, we collect the last strand's twists in a free group and use a Fox pairing to delete one vertex at a time. Lean checks both directions of this triangle test in the Artin presentation.

This work has not yet been reviewed by experts. The proofs, the Lean formalization and the text were produced by AI models from OpenAI, Anthropic and Google, working under the author's direction.
\end{abstract}
\medskip
\noindent\textit{MSC 2020:} 20F36, 05C78. \textit{arXiv subject:} math.GR.

\section{Introduction}

In the $n$-strand braid group $B_n$, the full twist $\Delta_n^2$ rotates all $n$ strands through one full turn and factors as a product of one full twist per pair of strands, but the order of the factors matters. Identifying strand pairs with edges of the complete graph $K_n$ on $\{1,\ldots,n\}$ turns a factor order into an edge list. Williams conjectured at Oberwolfach \cite[item 3(iii)]{owr} (and with Defant in \cite[Conjecture 5.3]{dw}; below, \emph{Williams's full-twist conjecture}) that a list gives $\Delta_n^2$ if and only if it satisfies a cyclic rule on every triangle. Necessity was known \cite[Theorem 5.2]{dw}, \cite[Theorem 4.2]{lw}, and Williams proved sufficiency for $n\le 6$ \cite[Section 2.2]{grant26}; Theorem~\ref{thm:main} establishes sufficiency for all $n\ge 1$ and gives a direct proof of necessity.

Place $1,\ldots,n$ counterclockwise on a circle and write $ij$ for an edge with $i<j$. Walking counterclockwise around the triangle $i<j<k$ from $i$ meets $ij,jk,ik$; a list of the edges of $K_n$ is \emph{cyclic} if its restriction to every $i<j<k$ is $ij,jk,ik$ or a cyclic rotation. Thus $12,23,13$ passes and $12,13,23$ fails.

Let $\sigma_1,\ldots,\sigma_{n-1}$ be the positive Artin generators of $B_n$. The Garside half-twist $\Delta_n$ satisfies
\[
 \Delta_1=1,\qquad \Delta_{m+1}=\Delta_m(\sigma_m\cdots\sigma_1)
 =(\sigma_1\cdots\sigma_m)\Delta_m,
\]
and $\Delta_n^2$ is the full twist. For $1\le i<j\le n$, let $B_{ij}$ be the square of Bessis's $c$-dual lift of $(ij)$ and $A_{ij}$ be the square of the Birman--Ko--Lee generator $a_{ji}$ \cite[Eq.~(4)]{bkl} (empty products equal $1$):
\[
 B_{ij}=U\sigma_{j-1}^2 U^{-1},\quad U=\sigma_i\cdots\sigma_{j-2},
 \qquad A_{ij}=V\sigma_i^2 V^{-1},\quad V=\sigma_{j-1}\cdots\sigma_{i+1}.
\]
Word reversal swaps $A_{ij}$ and $B_{ij}$ while fixing $\Delta_n^2$, so the $B$-product in list order matches the $A$-product in reverse list order.

\begin{theorem}\label{thm:main}
Let $n\ge 1$, set $N=\binom{n}{2}$ and let $w=(w_1,\ldots,w_N)$ list each edge of $K_n$ exactly once. Then
\[
 B_{w_1}\cdots B_{w_N}=\Delta_n^2
 \quad\Longleftrightarrow\quad w\text{ is cyclic}
 \quad\Longleftrightarrow\quad A_{w_N}\cdots A_{w_1}=\Delta_n^2.
\]
\end{theorem}

\begin{observation}\label{obs:dual-lift}
Write $s_i=(i\ i+1)$ and compose permutations from right to left. For $c=s_1\cdots s_{n-1}=(1\,2\cdots n)$, Bessis's $c$-dual lift of a transposition is the unique braid above it occurring in the Hurwitz orbit of $(\sigma_1,\ldots,\sigma_{n-1})$ \cite{bessis}, \cite[Theorem 3.2]{dw}. This orbit consists of the tuples obtained by adjacent moves $(x,y)\mapsto(xyx^{-1},x)$ and their inverses. Repeatedly moving $\sigma_{j-1}$ left to slot $i$ gives $U\sigma_{j-1}U^{-1}$ there. It projects to $(ij)$, so $B_{ij}$ is the square of the dual lift.
\end{observation}

\paragraph{The two conventions.}
Reversing the letters of each braid word while preserving signs defines an anti-automorphism of $B_n$ since the Artin relations are reversal-invariant. For $j>i+1$, $\sigma_i A_{ij}\sigma_i^{-1}=A_{i+1,j}$, so reversal sends $A_{ij}$ to $B_{ij}$ by induction on $j-i$ and fixes $\Delta_n$ by its two row decompositions. Thus the Birman--Ko--Lee squares $A_{ij}$ multiply in decreasing label order (in increasing order, $A_{12}A_{23}A_{13}\ne\Delta_3^2$). A factorization of $\Delta_n^2$ in $B_{ij}^{\pm1}$ is \emph{reduced} if it has minimal length; Observation~\ref{obs:minimality} shows that the length-$N$ factorizations of Theorem~\ref{thm:main} are reduced and use each $B_{ij}$ once (and similarly for $A_{ij}^{\pm1}$ by reversal).

\begin{observation}\label{obs:minimality}
These factorizations are reduced as products of $B_{ij}^{\pm1}$. The full twist has exponent sum $2N$ and each positive square contributes two. Thus at least $N$ factors are needed, with equality only for positive factors. Each pair has linking number one in the full twist, and $B_{ij}$ contributes one on $ij$ and zero elsewhere. Thus every pair must occur exactly once.
\end{observation}

\paragraph{Proof outline.}
Sufficiency (Sections~\ref{sec:collect}--\ref{sec:hubs}) is by induction on $n$. For $n=m+1$, twists on the last strand form a word $W$ in a free group $F_m$, reducing the claim to $W=c_m\cdots c_1$; deleting one generator reduces this to $m-1$ once the remaining factors lie in a subgroup $H_i$ (Step~1). Section~\ref{sec:delete} introduces a Fox pairing vanishing on $H_i$ (Step~2) with a deletion formula (Step~3), and Section~\ref{sec:hubs} proves the vanishing (Step~4). Section~\ref{sec:necessity} proves necessity on three strands, and Section~\ref{sec:formal} describes the Lean proof.

\section{Background and the conjecture}\label{sec:order}

For a finite Coxeter group $W$ ($S_n$ in type A) and Coxeter element $c$, the noncrossing partition lattice $\mathrm{NC}(W,c^{-1})$ is the interval $[1,c^{-1}]$ in reflection length order, with cover $u<ut$ labeled by $t$. An \emph{EL-shelling order} on the reflections gives every interval a unique increasing maximal chain, lexicographically first among its maximal chains. Williams's full-twist conjecture \cite[Conjecture 5.3]{dw} states that a reflection order yields $\Delta^2$ in the squares of Bessis's $c$-dual lifts if and only if it is an EL-shelling order of $\mathrm{NC}(W,c^{-1})$. For $W=S_n$ and $c=(1\,2\cdots n)$, the rank-two condition on triples is our cyclic order \cite[Section 5.3]{dw}, matching Williams's Oberwolfach conjecture \cite[item 3(iii)]{owr} for Birman--Ko--Lee squares $a_{ji}^2=A_{ij}$ (read in decreasing label order).

Prior work settled necessity and the EL-shelling equivalence: Defant and Williams \cite[Theorem 5.2]{dw} prove every full-twist order is an EL-shelling order, and Liu and Williams \cite[Theorem 4.2]{lw} record Williams's 2025 proof that full-twist words respect all rank-two orders while noting the converse is open (they also give a positive presentation of the type A pure braid group \cite[Theorem 6.4]{lw}). Conversely, Hugh Thomas reduced sufficiency for EL-shellings to finite checks---just $A_4$ in type A \cite[Section 5.3]{dw}---and Cainelli, Paolini and Zaccaria \cite[Theorems 1.3 and 3.4, Remark 3.7]{cpz} complete all finite types. For the braid product itself, Williams verified $n\le 6$ in linear type A \cite[Section 2.2]{grant26}; Theorem~\ref{thm:main} proves all $n\ge 1$.

For complex reflection groups, Williams \cite[Theorems 1.18 and 1.19]{ch} proves two existence results: for a suitable order one can choose the lifts, and for the dual lifts one can choose an order (see also \cite[Corollary 3.12]{dw}); Theorem~\ref{thm:main} fixes the lifts and characterizes all orders. Outside type A, the EL criterion fails in Coxeter type $B_3$ \cite{heb}, \cite[Remark C.4]{ch}. Williams's revised conjecture \cite[Conjecture 2.2]{grant26}, \cite[Conjecture 9.1]{ch} tests all codimension-two reflection flats and remains open in general; in type A the added crossing flats have only two reflections, so it reduces to our triangle test \cite[Appendix A.6]{ch} (without proving type A). The $K_6$ count is $4\,218\,480$ \cite[Section 1]{grant26}, \cite{hea}, correcting $4\,218\,360$ in \cite[item 3(i)]{owr}, \cite[Section 5.3]{dw}. Appendix~\ref{app:variants} records the earlier $c$-convention \cite{grant,dsw} and the $K_6$ recurrence.

\section{Collecting the last strand}\label{sec:collect}

Write $P(S)$ for the reversed product of the $A$'s on an edge list $S$. The case $n=1$ is immediate. Assume sufficiency through $m$ vertices and add a vertex $p=m+1$ (a \emph{hub}); edges $ip$ are \emph{spokes} and edges on $1,\ldots,m$ are \emph{internal}.

Let $B_m$ act on the left on the free group $F_m=\langle c_1,\ldots,c_m\rangle$: for $x=c_i$, $y=c_{i+1}$, let $\sigma_i$ send $(x,y)\mapsto(y,yxy^{-1})$ and fix all other $c_l$. These obey the braid relations and fix $D=c_m\cdots c_1$. Since $\sigma_1\cdots\sigma_{m-1}$ sends $c_i\mapsto c_{i+1}$ ($i<m$) and $c_m\mapsto Dc_1D^{-1}$, its $m$th power $\Delta_m^2$ conjugates by $D$. Write $T_S$ for the action of $P(S)$ (so $T_{LR}=T_RT_L$) and $T_{ij}=T_{(ij)}$. Substituting $A_{ij}$ gives $T_{ij}(c_l)=gc_lg^{-1}$ with:
\[
\begin{array}{c|cccc}
 l & l\notin[i,j] & i & i<l<j & j\\ \hline
 g & 1 & c_j & c_jc_ic_j^{-1}c_i^{-1} & c_jc_i
\end{array}
\]
Thus erasing $c_k$ ($c_k\mapsto 1$, fixing other $c_l$) deletes vertex $k$ and its edges from $T_S$. For $x=c_k$, set
\[
 H_k=\langle c_l\ (l<k),\ x^{-1}c_l x\ (l>k)\rangle,\qquad J_k=xH_kx^{-1}.
\]
By the table, $T_{km}$ fixes the displayed generators of $H_k$ other than the $m$-indexed one, and $T_{1k}$ fixes those of $J_k$ other than the $1$-indexed one.

Spokes move past internal twists at the cost of the braid action: the anti-homomorphism $\lambda\colon F_m\to B_{m+1}$ sending $c_i\mapsto A_{ip}$ satisfies $g\lambda(v)g^{-1}=\lambda(g\cdot v)$ for $g\in B_m$ (checked on generators in Appendix~\ref{app:equivariance} and \texttt{ArtinAction.lean}).

\subsection*{Step 1 (Collection and deletion).}
\emph{Assume sufficiency through $m$ vertices and let $w$ be cyclic on $K_{m+1}$.}
\begin{enumerate}
\item \emph{$P(w)=\Delta_m^2\lambda(W)$ where $W=\prod_{ip\text{ in }w} T_{L_i}^{-1}c_i$ ($L_i$ the internal edges before $ip$), and $W=D$ implies $P(w)=\Delta_{m+1}^2$.}
\item \emph{Rotate the initial internal block of $w$ to the end so the first edge is a spoke $ip$. If every factor of $W$ after $c_i$ lies in $H_i$, then $W=D$.}
\end{enumerate}
For~(1), moving each spoke past earlier internal factors via $\lambda(c_i)g=g\lambda(g^{-1}\cdot c_i)$ collects the cyclic internal sublist $w_{\mathrm{int}}$ on the left, where $P(w_{\mathrm{int}})=\Delta_m^2$ by induction, giving $P(w)=\Delta_m^2\lambda(W)$. Cancellation gives $\lambda(D)=A_{1p}\cdots A_{mp}=(\sigma_m\cdots\sigma_1)(\sigma_1\cdots\sigma_m)$, which commutes with $B_m$ since $B_m$ fixes $D$; the two row decompositions of $\Delta_{m+1}$ then yield $\Delta_m^2\lambda(D)=\Delta_{m+1}^2$.

For~(2), rotating an initial internal block $K$ applies $T_K$ to $W$ and fixes $D$. For $m=1$, $W=D$ directly. Otherwise, adjoining $c_i$ to the displayed generators of $H_i$ gives a basis of $F_m$, and $c_i^{-1}D$ is the descending product of those generators, so $W,D\in c_iH_i$. Erasing $c_i$ maps that basis of $H_i$ bijectively onto $\{c_l:l\ne i\}$, hence is injective on $c_iH_i$. By the table, erasure deletes vertex $i$ from $W$, so the images agree by induction on $m$, giving $W=D$.

\section{A Fox pairing and vertex deletion}\label{sec:delete}

Define a Fox pairing $E\colon F_m\times F_m\to\mathbb{Z}[F_m]$ (with the opposite left/right Fox-derivative sides from Massuyeau and Turaev \cite[Section 2.2]{mt}): for $x=c_i,y=c_j$,
\[
 E(x,y)=\begin{cases}
 0&i>j,\\1-x&i=j,\\(1-y)(1-x)&i<j,
 \end{cases}\qquad
 \begin{aligned}
 E(uv,w)&=E(u,w)v+E(v,w),\\
 E(u,vw)&=E(u,v)+vE(u,w).
 \end{aligned}
\]
These rules respect free cancellation and are $B_m$-equivariant, $E(Tu,Tv)=TE(u,v)$: for $x=c_i,y=c_{i+1},t=yxy^{-1}$, we get $E(t,y)=0$, $E(y,t)=(1-t)(1-y)$, $E(t,t)=1-t$; for $z\notin\{x,y\}$ and any word $v$ in $x,y$, $E(z,v)=(1-v)(1-z),E(v,z)=0$ when $z$ precedes $\{x,y\}$, and $E(z,v)=0,E(v,z)=(1-z)(1-v)$ when $z$ follows it.

\subsection*{Step 2 (Subgroup kernels).}
\emph{For $x=c_k$ and $u,v\in F_m$, $E(x,v)=0\iff v\in H_k$ and $E(u,x)=0\iff u\in J_k$.}

Indeed, $E(x,-)$ vanishes on the displayed basis of $H_k$. Adjoining $x$ gives a basis of $F_m$; on a reduced word in it, $E(x,v)$ sums prefixes before $x$ minus prefixes through $x^{-1}$, times $1-x$ on the right. These record distinct edges on a simple path in the Cayley tree, so they cannot cancel, and a nonzero finite sum cannot be right-invariant under $x$. Reading suffixes gives $J_k$.

\subsection*{Step 3 (Deletion formula).}
\emph{Write bars for erasure of $x=c_k$, and let $h\colon\langle c_l:l\ne k\rangle\to H_k$ be the inverse of erasure on $H_k$, extended to group rings. If $E(u,x)=E(x,v)=0$, then}
\begin{equation}\label{eq:deletion}
 E(u,v)=h(E(\bar u,\bar v))x^{-1}.
\end{equation}

By Step~2, $u=xh(\bar u)x^{-1}$ and $v=h(\bar v)$. For letters $a,b\ne x$, $E(xh(a)x^{-1},h(b))$ equals $E(a,b)x^{-1}$ (both indices below $k$), $x^{-1}E(a,b)$ (both above $k$), $0$ ($a$ above $b$), or $x^{-1}(1-b)x(1-a)x^{-1}$ ($a$ below $b$), matching $h(E(a,b))x^{-1}$. The product rules extend \eqref{eq:deletion} to words since $x^{-1}u=h(\bar u)x^{-1}$.

\section{Vanishing of the pairing}\label{sec:hubs}

Read a cyclic list around a circle; between two spokes, let $S$ list the internal edges strictly between them in forward order. For example, for $m=3$ and hub $p=4$, the cyclic list $(12,24,23,34,14,13)$ has $S=(13,12)$ between consecutive spokes $14$ and $24$: scanning backward from $24$ gives $T_{12}^{-1}c_2=c_1^{-1}c_2c_1\in H_1$ (no $c_3$), fixed by $T_{13}^{-1}$, so $E(T_Sc_1,c_2)=T_SE(c_1,T_S^{-1}c_2)=0$.

\subsection*{Step 4 (Vanishing of the pairing).}
\emph{For $m\ge 1$, assume the braid identity holds through $m$ vertices. Then $E(T_Sc_i,c_j)=0$ in both settings on internal vertices $1,\ldots,m$:}
\begin{enumerate}
\item \emph{(One hub) In a cyclic list on $1,\ldots,m,p$, $S$ runs from $ip$ to $jp$ with $i\ne j$.}
\item \emph{(Two hubs) In a cyclic list on $1,\ldots,m,a,b$ (circular order) with spokes $ka,kb$, cut immediately after $ab$ to get a linear list and let $S$ run from $ia$ to $jb$ with $ia$ before $jb$.}
\end{enumerate}

In~(2), triangle $k,a,b$ puts $kb$ before $ka$ after $ab$, so $i\ne j$. Both parts are vacuous for $m=1$. We induct on $m$, and at fixed $m$ on the number of spokes strictly between the endpoints (counting both hubs in~(2)). Deleting a hub and its incident edges preserves cyclicity.

\paragraph{Splitting at an intervening spoke.}
An intervening spoke has internal endpoint $k\notin\{i,j\}$ (in~(2), $ib$ precedes $ia$ and $ja$ follows $jb$). Split $S=LR$ there; by equivariance we want $E(u,v)=0$ for $u=T_Lc_i$, $v=T_R^{-1}c_j$. Shorter intervals give $E(u,c_k)=E(c_k,v)=0$: in~(1) by~(1) twice; in~(2), at $ka$ by~(1) on the left (deleting $b$) and~(2) on the right, and at $kb$ by~(2) on the left and~(1) on the right (deleting $a$). Deleting vertex $k$ gives $E(\bar u,\bar v)=0$ by induction on $m$, so Step~3 (\eqref{eq:deletion}) finishes this case.

\paragraph{Extreme-generator scans.}
In a one-hub list on $1,\ldots,m,p$, scan backward from $jp$ ($j\ne m$), stopping before $mp$; let $R$ list the internal edges scanned so far in list order. We claim $T_R^{-1}c_j$ has no $c_m$. By the table only an edge $km$ could introduce $c_m$. At $km$, treat $m,p$ as hubs: in the cut after $mp$, $km$ precedes $jp$, and $k\ne j$ since triangle $jmp$ puts $jp$ before $jm$. Part~(2) at $m-1$ and equivariance put $T_R^{-1}c_j$ (with $c_m$ erased) in $H_k$; having no $c_m$, it is fixed by $T_{km}^{-1}$.

Symmetrically, scanning forward from $ip$ ($i\ne 1$) before $1p$ keeps $T_Rc_i$ free of $c_1$: rotate vertices to $2,\ldots,m,p,1$, and at $1k$ apply~(2) with hubs $p,1$ from $ip$ to $k1$ (writing $1$ last) to put $T_Rc_i$ in $J_k$ without $c_1$, fixed by $T_{1k}$.

\paragraph{Consecutive spokes.}
When no spoke intervenes, four cases cover $(i,j)$:
\begin{enumerate}
\item[(i)] \emph{$i,j\ne m$.} The backward scan (in~(2), after deleting $a$, stopping before $mb$) keeps $T_S^{-1}c_j$ free of $c_m$. Since $i\ne m$, $E(c_i,T_S^{-1}c_j)$ uses only labels $<m$, so deleting vertex $m$ leaves it unchanged; it vanishes by induction on $m$, giving $E(T_Sc_i,c_j)=0$ by equivariance.
\item[(ii)] \emph{$i,j\ne 1$.} Symmetrically, the forward scan (deleting $b$ in~(2)) keeps $T_Sc_i$ free of $c_1$, so $E(T_Sc_i,c_j)$ uses only labels $>1$ and vanishes by induction on $m$ after deleting vertex $1$.
\item[(iii)] \emph{$(i,j)=(m,1)$.} No $km$ lies in $S$, since the triangle with $k,m$ and the starting hub would force a spoke at $k$ first; thus $T_Sc_m=c_m$ and $E(c_m,c_1)=0$.
\item[(iv)] \emph{$(i,j)=(1,m)$.} The edge $1m$ lies in $S$: in~(1) by triangle $1mp$, and in~(2) since the spokes appear as $1b,1a,mb,ma$ and $1m$ lies between $1a,ma$ and between $1b,mb$, hence between $1a$ and $mb$. Let $R$ be the complementary internal list so $SR$ is cyclic on $1,\ldots,m$. Insert a hub $p$ with $1p$ just before $S$ and $kp$ just after $1k$ ($k>1$). Triangles on $1,k,p$ pass directly and those on $k,l,p$ ($1<k<l$) copy $1,k,l$, so the list is cyclic with $mp$ inside $S$. Scanning backward over $R$ from $1p$ avoids $mp$, so $T_R^{-1}c_1$ has no $c_m$. By the $m$-vertex braid identity, $T_RT_S$ conjugates by $D$, and $T_R$ fixes $D$; writing $D=c_m(c_{m-1}\cdots c_1)$ gives
\[
 T_Sc_1=D(T_R^{-1}c_1)D^{-1}\in J_m,
\]
so $E(T_Sc_1,c_m)=0$ by Step~2, closing both inductions.
\end{enumerate}

\paragraph{Proof of sufficiency in Theorem~\ref{thm:main}.}
Rotate $w$ to start with a spoke $ip$. For each later spoke $jp$, Step~4(1), equivariance and Step~2 give $T_{L_j}^{-1}c_j\in H_i$. Step~1 yields $W=D$ and $P(w)=\Delta_{m+1}^2$, completing the induction; reversal gives the $B$-product.

\section{Necessity}\label{sec:necessity}

We show that $A_{w_N}\cdots A_{w_1}=\Delta_n^2$ forces $w$ to be cyclic. This direction also follows from \cite[Theorem 5.2]{dw} and \cite[Theorem 4.2]{lw}; here is a self-contained proof (its final three-strand test is the one checked in \texttt{Triangle.lean}).

In the $B_n$-action on $F_n$, erase all but three generators and renumber them in order. By the table, $P(w)$ acts as the restricted list and $\Delta_n^2$ conjugates by $c_3c_2c_1$. Define $\varphi\colon F_3\to\operatorname{Sym}(\{0,1,2\})$ by $c_1,c_2\mapsto(0\,1)$ and $c_3\mapsto(0\,2)$, apply $\varphi$ to the image of $c_1$, and evaluate at $0$. Conjugation by $c_3c_2c_1$ gives $0$, whereas $(12,13,23)$, $(13,23,12)$ and $(23,12,13)$ give $2,1,1$. Hence every triangle is cyclic, proving Theorem~\ref{thm:main}.

\section{Formal verification}\label{sec:formal}

The Lean companion proves Theorem~\ref{thm:main} as \texttt{Challenge.fullTwist}:
\begin{quote}\small\ttfamily\raggedright\noindent
theorem fullTwist (n : $\mathbb{N}$) (hn : 1 $\le$ n)\\
\hspace*{1.5em}(w : List Edge) (h : listing n w) :\\
\hspace*{1.5em}(full n (w.flatMap B) $\leftrightarrow$ cyclic n w) $\wedge$\\
\hspace*{1.5em}(full n (w.reverse.flatMap A) $\leftrightarrow$ cyclic n w)
\end{quote}
Here \texttt{listing n w} states that \texttt{w} is duplicate-free with elements exactly the pairs $(i,j)$, $1\le i<j\le n$; \texttt{cyclic n w} puts the positions of $(i,j),(j,k),(i,k)$ in cyclic order for all $i<j<k$; \texttt{w.flatMap B} and \texttt{w.reverse.flatMap A} are $B_{w_1}\cdots B_{w_N}$ and $A_{w_N}\cdots A_{w_1}$; and \texttt{full n v} asserts \texttt{Cong (Artin n)} congruence of \texttt{v} with \texttt{half n ++ half n} (the first row decomposition of $\Delta_n^2$).

\begin{observation}\label{obs:braid-equality}
Lean represents a word as a list of signed natural-number indices. The relation \texttt{Cong (Artin n)} allows cancellation at any index and Artin moves only at indices from $1$ to $n-1$. On words in this range it agrees with equality in $B_n$. Indeed, erasing all other letters throughout a derivation preserves each move or makes it trivial. Conversely, every ordinary Artin move and cancellation is allowed.
\end{observation}

\texttt{Observations.lean} and \texttt{ObservationAxioms.lean} prove Observations~\ref{obs:dual-lift}--\ref{obs:braid-equality} and restate Theorem~\ref{thm:main} and Observation~\ref{obs:minimality} directly in the quotient group $B_n$. All these proofs use only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound} (Observation~\ref{obs:braid-equality} uses only \texttt{propext} and \texttt{Quot.sound}). The EL-shelling equivalence is cited, and the $K_6$ count is computed separately in Python. See the \href{https://github.com/6/clank-lab/tree/full-twist-v1/results/full-twist}{Lean sources, proof guide and counting script}.

\begin{appendices}

\section{Equivariance of \texorpdfstring{$\lambda$}{lambda}}\label{app:equivariance}

For $s=\sigma_i\in B_m$ ($1\le i<m$) and $t=\sigma_{i+1}$, $g\lambda(v)g^{-1}=\lambda(g\cdot v)$ reduces to showing that conjugation by $s$ fixes $A_{kp}$ ($k\notin\{i,i+1\}$), sends $A_{ip}$ to $A_{i+1,p}$, and preserves $A_{ip}A_{i+1,p}$. For $k>i+1$, $s$ commutes with $A_{kp}$. For $k<i$, $s(ts)=(ts)t$ moves $s$ past $\sigma_{i+1}\sigma_i$ in the conjugator of $A_{kp}$ as $t$, which commutes with generators $\le i-1$ and cancels. For $k\in\{i,i+1\}$, stripping $\sigma_m\cdots\sigma_{i+2}$ leaves $(ts^2t^{-1},t^2)$; using $sts=tst$ gives $s(ts^2t^{-1})s^{-1}=t(sts)t^{-1}s^{-1}=t(tst)t^{-1}s^{-1}=t^2$ and $s(ts^2t)=(sts)st=(tst)st=ts(tst)=ts(sts)=(ts^2t)s$.

\section{Conjecture variants and the \texorpdfstring{$K_6$}{K6} count}\label{app:variants}

\paragraph{Cycle conventions.}
In $\mathrm{NC}(S_n,c^{-1})$ for $c=(1\,2\cdots n)$, disjoint transpositions commute, so one of their two orders increases. Each triple $i<j<k$ gives a block $\{i,j,k\}$; with $a=(ij),b=(jk),d=(ik)$, we have $ab=bd=da=(i\,j\,k)$, so maximal chains for $(i\,j\,k)^{-1}$ are $ba,db,ad$, and one increases precisely for rotations of $a,b,d$ \cite[Section 5.3]{dw}. The 2018 proposal \cite[Conjecture 7]{grant} and \cite[Conjecture 7.7]{dsw} use $c$ instead; the cyclic order $b,d,a$ has \emph{two} increasing chains $bd,da$ for $c$ \cite[Example 7.8]{dsw}, motivating $c^{-1}$.

\paragraph{Six-vertex count.}
Let $X_n$ be the set of cyclic edge lists of $K_n$. In He's subset recurrence \cite{hea}, $f(S)$ counts completions of a valid prefix with edge set $S$: in any triangle with one edge in $S$, forbid its cyclic predecessor next, and sum $f(S\cup\{e\})$ over allowed unused $e$ from $f(E(K_6))=1$. Each list in $X_6$ has $15$ cyclic rotations, one starting with $12$, giving
\[
 f(\{12\})=281\,232,\qquad |X_6|=15\cdot 281\,232=4\,218\,480,
\]
matching \cite[Section 1]{grant26} and \cite{hea}; the value $4\,218\,360$ in \cite[item 3(i)]{owr}, \cite[Section 5.3]{dw} differs by $120$ (eight rotation classes, cause unknown). The accompanying Python script (Section~\ref{sec:formal}) computes both counts.

\end{appendices}


\begingroup\footnotesize
\begin{thebibliography}{99}
\setlength{\itemsep}{0pt}
\bibitem{cpz} E. Cainelli, G. Paolini and R. Zaccaria. \href{https://arxiv.org/abs/2610.11728}{Noncrossing combinatorics of quasi-Coxeter elements}. arXiv:2610.11728, 2026.
\bibitem{dw} C. Defant and N. Williams. \href{https://arxiv.org/abs/2608.06225}{Noncrossing combinatorics, the full twist, and decategorification of knot invariants}. arXiv:2608.06225, 2026.
\bibitem{dsw} C. Defant, M. Sherman-Bennett and N. Williams. \href{https://arxiv.org/abs/2509.11497}{Permutahedron triangulations via total linear stability and the dual braid group}. arXiv:2509.11497, 2025.
\bibitem{heb} Z. He. \href{https://zenodo.org/records/24807416}{An EL-shelling order in type $B_3$ whose dual squares miss the full twist}. Zenodo 24807416, December 4, 2026. Removed December 18, 2026.
\bibitem{hea} Z. He. \href{https://zenodo.org/records/24807904}{Cyclic edge labels: enumeration, completion and local moves}. Zenodo 24807904, December 4, 2026. Removed December 18, 2026.
\bibitem{grant} N. Williams. \href{https://personal.utdallas.edu/~nxw170830/docs/Grants/NSF_2018.pdf}{Geometry of braid groups in combinatorics}. NSF proposal, 2018.
\bibitem{owr} N. Williams. \href{https://ems.press/content/serial-article-files/53596\#page=64}{The full twist}. Open problem session, \emph{Enumerative Combinatorics}, Oberwolfach Report 2/2026, pp.~144--145. \href{https://doi.org/10.4171/OWR/2026/2}{doi:10.4171/OWR/2026/2}.
\bibitem{ch} N. Williams. \href{https://arxiv.org/abs/2612.32697}{Chataland: Pure noncrossing spaces}. arXiv:2612.32697, 2026.
\bibitem{grant26} N. Williams. \href{https://personal.utdallas.edu/~nxw170830/docs/Grants/NSF_2026.pdf}{Combinatorics of the full twist}. NSF proposal, 2026.
\bibitem{bessis} D. Bessis. \href{https://doi.org/10.1016/j.ansens.2003.01.001}{The dual braid monoid}. \emph{Ann. Sci. Éc. Norm. Supér.} (4) \textbf{36} (2003), 647--683.
\bibitem{lw} J. Liu and N. Williams. \href{https://math.mit.edu/research/highschool/primes/materials/2025/Liu-Williams.pdf}{Full-twist presentations for fundamental groups of complements of complexified hyperplane arrangements}. MIT PRIMES, 2026.
\bibitem{bkl} J. Birman, K.~H. Ko and S.~J. Lee. \href{https://doi.org/10.1006/aima.1998.1761}{A new approach to the word and conjugacy problems in the braid groups}. \emph{Adv. Math.} \textbf{139} (1998), 322--353.
\bibitem{mt} G. Massuyeau and V. Turaev. \href{https://doi.org/10.5802/aif.2834}{Fox pairings and generalized Dehn twists}. \emph{Ann. Inst. Fourier} \textbf{63} (2013), 2403--2456.
\end{thebibliography}
\endgroup
\end{document}